\documentclass[11pt,a4paper]{article}
\usepackage[margin=0.86in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}

\newcommand{\Op}{\operatorname{Op}^{\mathrm W}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sech}{\operatorname{sech}}
\title{Bare joint calibration of null-cone area loss:\\exact minimax error and a critical mean-clock budget}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\ \small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}\\ \small \texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}\setlength{\emergencystretch}{2em}
For an exact finite polarized null-cone sector we determine the uniform error of a displacement-covariant joint phase-space measurement, with arbitrary density seed, reporting the unsmoothed classical area-loss function on nominal coherent inputs. The error infimum has an explicit angular integral formula and is not attained: the optimal sequence squeezes the constant radial momentum while leaving the other pairs in vacuum. A conditional mean of the actual positive uncut clock on the seed preserves this infimum above an explicit critical budget, and strictly increases it below that budget whenever feasible. Equality at the critical budget holds if a strictly lower-clock state exists; we construct such a state for the genuine two-pair thin-cut model.
\end{abstract}

\section{Model and calibration question}
A companion study \cite{TaoGaussian} treats the threshold for exact Gaussian-smoothed target calibration by direct effects and joint readout. The present question instead fixes the bare classical target and asks for its minimax uniform error over density seeds and the effect of a mean-clock budget.
In the capped incoming chart of Chandrasekaran \cite{Chandra}, radiative data determine the focusing scalar $\Xi_y(v)$ along each generator. At fixed round corner density $R^2\epsilon_0$, with $\int_{S^2}\epsilon_0=4\pi$, the normalized uniform-displacement area loss is
\begin{equation}
 f_{\rm glob}=\int_{S^2}e^{-\Xi_y(1)}d\varpi(y),\qquad d\varpi=\epsilon_0/(4\pi).
 \label{eq:glob}
\end{equation}
We retain one exact geodesic polarization, a globally smooth angular section and all radial cosine pairs $0,\ldots,N$, $N\ge1$, in the finite canonical sector. Its physical normalization is reconstructed below. With dimensionless canonical commutators $[Q_j,P_l]=i\delta_{jl}$, the resulting response is
\begin{equation}
 f(z)=\int_{S^2}\exp[-w(y)(\eta P_0^2+
 \sum_{j=1}^N\eta_j(Q_j^2+P_j^2))]d\varpi(y),
 \label{eq:f}
\end{equation}
where $z$ denotes classical real coordinates, $0<\eta_j\le\eta=\max_j\eta_j\in(1/2,1)$, and $0\le w\le1$ has a positive-measure plateau $w=1$. The constant coordinate $Q_0$ is absent from the scalar, but its conjugate momentum and the full canonical pair are retained. Put $m=N+1$.

For unchanged nominal coherent inputs $|c\rangle$, $c\in\R^{2m}$, consider a normalized covariant joint phase-space POVM with any positive trace-one density seed $\sigma$, followed by reporting exactly $f(z)$ at its outcome $z$. Joint covariant measurement uncertainty is a classical problem \cite{Werner,BLW}; here the scalar and postprocessing are fixed, and the target is the original bare $f(c)$, with no prescribed smoothing. Write $F_\sigma(c)$ for the mean report and $\mathcal E(\sigma)=\sup_c|F_\sigma(c)-f(c)|$.
We also consider a conditional seed resource $\tr(\sigma\widehat{\mathfrak C})\le B$, where $\widehat{\mathfrak C}$ is the actual positive uncut restricted clock, not a number-operator bound. This is an additional measurement contract, not a requirement imposed by the primary. The nominal inputs and their clocks are unchanged.

Define
\begin{equation}
 A(w)=(1+\eta w)^{-1/2}\prod_{j=1}^N(1+2\eta_jw)^{-1},
 \quad M_*=\int A(w(y))d\varpi(y).
 \label{eq:M}
\end{equation}
In the momentum representation of pair zero denote the genuine partial focusing operator at fixed momentum $p$ by $H_{y,v}(p)$ on the remaining $N$ pairs. Its definition and domain are given below; in particular there is no derivative in $p$. Let $\Omega$ be the joint vacuum of the nonconstant Williamson pairs and put
\begin{equation}
 B_*=R\int d\varpi(y)\int_\epsilon^1
       \langle\Omega,e^{H_{y,v}(0)}\Omega\rangle\,dv.
 \label{eq:Bstar}
\end{equation}
This is a finite number, not the expectation in a full sharp-momentum state.

\begin{theorem}\label{thm:main}
For each fixed stipulated physical model the unrestricted infimum of $\mathcal E$ over all density seeds equals $1-M_*$ and is not attained. Let $\mathcal R(B)$ be the same infimum under the mean-clock condition, with $+\infty$ for an empty class. Then
\[
 B>B_* \ \Longrightarrow\ {\cal R}(B)=1-M_*,
 \qquad B<B_*\ \Longrightarrow\ {\cal R}(B)>1-M_* .
\]
At $B=B_*$ equality holds whenever some density has mean clock strictly below $B_*$. Such a density exists in the actual $N=1$ model for each sufficiently thin positive cut $d=1-\epsilon$, fixed $\eta\in(1/2,1)$ and fixed smooth angular profile, with physical radius chosen as in the canonical normalization below. All equality statements concern unattained infima. For general cuts or larger menus the critical equality is conditional, and no formula for the larger error at subcritical feasible budgets is asserted.
\end{theorem}
The finite sector is quantized after the classical polarization and angular restriction. We do not infer a full gravitational measurement result, fluctuating corner constraints, a bounded outgoing diamond, physical implementation of the device seed, or a sharp spectral-cap tradeoff.

\section{Characteristic data and the global shape}

Fix corner density $R^2\epsilon_0$, with total area $4\pi R^2$, and fix the angular identification and the other corner data of the incoming chart. The conformal shape itself may fluctuate. The two shape coordinates of \cite[Eq.~(4.17)]{Chandra} have target metric $d(z^1)^2+e^{2z^1}d(z^2)^2$. The line $z^2=0$ is totally geodesic, with unit tangent metric, so its scalar characteristic transfer is exact.

To obtain a globally smooth angular section on the sphere, choose a point $o$ and a smooth orthonormal frame of the reference round metric $g_0$ on $S^2\setminus\{o\}$, for example its stereographic frame. Let $A$ be the symmetric trace-free endomorphism with eigenvalues $1,-1$ in this frame. For small $t>0$, choose $b_t$ smooth, between zero and one, zero on the radius-$t$ cap and one outside the radius-$2t$ cap. Set
\[
 I_t=\int_{S^2}b_t^2\epsilon_0,\qquad
 \chi_t=b_t/\sqrt{I_t},\qquad \chi_*=\frac1{\sqrt{I_t}}.
\]
The angular weight in \eqref{eq:f} is $w=b_t^2$. The endomorphism $\chi_t A$, extended by zero, is smooth on the sphere. Prescribe the shape metric as
\begin{equation}
 \overline q(v,y)(X,Y)
 =g_0\bigl(X,\exp[\chi_t(y) z(v)A(y)]Y\bigr).
 \label{eq:shape}
\end{equation}
It is positive definite and has determinant one relative to $g_0$. This construction makes no assumption of a globally nonvanishing polarization frame, and requires no angular discontinuity. Each chosen finite cap gives smooth data.

For the actual symmetric characteristic triangle of \cite[Appendix A.4]{Chandra}, put $d=1-\epsilon$, $D=d/2$, $w=1-r-l$, $s=r-l$, with $r,l\geq0$, $r+l\leq d$. In the geodesic polarization, its scalar field satisfies
\begin{equation}
 Z_{rl}=\frac{Z_r+Z_l}{w},\qquad W=wZ,\qquad W_{ww}-W_{ss}=0.
 \label{eq:wave}
\end{equation}
The second relation follows directly by rewriting the first in $(w,s)$. Along the side $r+l=d$, the canonical value and momentum are
\begin{equation}
 Q=Z,\qquad P=-\frac{\epsilon^2 R^2}{8\pi G_N}Z_w,
 \qquad W|_{w=\epsilon}=\epsilon Q,\quad W_w|_{w=\epsilon}=Q-bP,
 \quad b=\frac{8\pi G_N}{\epsilon R^2}.
 \label{eq:canonical}
\end{equation}
The symmetric chart for one cone uses only the half-side $r\in[0,D]$ in the symplectic pairing. Let
\begin{equation}
 f_0(r)=\sqrt{2/d},\qquad
 f_n(r)=\frac{2}{\sqrt d}\cos(k_n(2r-d)),\quad k_n=\frac{n\pi}{d},
 \qquad 1\le n\le N.
 \label{eq:cos}
\end{equation}
These are orthonormal on the half-side and extend by reflection to the other half. The nonconstant derivatives are mutually orthogonal with squared norms $4k_n^2$. The actual separable data are
\begin{equation}
 Q(r,y)=\chi_t(y)\sum_{n=0}^N q_n f_n(r),\qquad
 P(r,y)=\chi_t(y)\sum_{n=0}^N p_n f_n(r).
 \label{eq:initial}
\end{equation}
Because $\int\chi_t^2\epsilon_0=1$, the one-form $\int\epsilon_0\int_0^D P\,\delta Q\,dr$ is exactly $\sum p_n\delta q_n$. This fixes $[\widehat q_n,\widehat p_m]=i\hbar\delta_{nm}$ without an additional scale. Reflection symmetry gives identical axis profiles. On either axis $w=v$, $s=\pm(1-v)$, solution of \eqref{eq:wave} using \eqref{eq:canonical} yields the common scalar profile, with $\chi_t$ omitted,
\begin{align}
 z(v)&= f_0(q_0-bp_0+b\epsilon p_0/v)
        +\sum_{n=1}^N\big(F_n(v)q_n+bH_n(v)p_n\big),\label{eq:z}\\
 F_n(v)&=\frac{2(-1)^n}{\sqrt d\,v}
       \left(\epsilon\cos^2\theta_n+k_n^{-1}\sin\theta_n\cos\theta_n\right),
 \qquad \theta_n=k_n(v-\epsilon), \notag\\
 H_n(v)&=-\frac{2(-1)^n}{\sqrt d\,k_n v}\sin\theta_n\cos\theta_n .
 \notag
\end{align}
In fact $W_w=Q-bP$ is the derivative initial datum for each wave oscillator, and its spatial cosine on either axis is $(-1)^n\cos\theta_n$. The constant mode is the actual zero-frequency solution, not an incorrectly normalized limit of $f_n$.

The focusing in \cite[Eqs.~(3.26), (C.22)]{Chandra} is exactly
\begin{equation}
 \Xi_y(v)=\frac{\chi_t(y)^2}{4}\int_\epsilon^v s\,z'(s)^2\,ds.
 \label{eq:Xi}
\end{equation}
For \eqref{eq:shape}, the squared trace contraction of the logarithmic radial derivative is $2\chi_t^2 z'^2$, giving the factor $1/4$ in \eqref{eq:Xi}. Angular derivatives of the fixed frame do not enter this generator-wise focusing expression. All profiles are smooth at fixed $\epsilon>0$ and finite phase vectors give finite focusing. The incoming expansion remains positive by the exponential slope relation in \cite[Eq.~(3.26b)]{Chandra}. This is a capped incoming chart, not a claim about smooth vertices or a bounded full spacetime. The actual uniform-displacement loss of \cite[Eq.~(4.37)]{Chandra} is $2R\int e^{-\Xi_y(1)}\epsilon_0$, thus \eqref{eq:glob}.

\section{Full radial canonical normal form}

The flux identity of \cite[Eq.~(C.34)]{Chandra} follows in the polarized scalar equation by differentiation:
\[
 \partial_l(w^4 Z_r^2)+\partial_r(w^4 Z_l^2)
       =-2w^3(Z_r-Z_l)^2.
\]
Integration over the triangle yields
\[
 \epsilon^4\int_0^d(Z_r^2+Z_l^2)dr\le
 2\int_\epsilon^1 v^4 z'(v)^2dv
 \le2\int_\epsilon^1 v z'(v)^2dv,
\]
where the scalar angular factor has been omitted. On the outer side $Q_r=Z_r-Z_l$ and $(2b/\epsilon)P=Z_r+Z_l$. The sum of squares is half the sum of these squared combinations, and symmetry doubles the half-side integral. Thus with the angular factor omitted the scalar integral in \eqref{eq:Xi} is at least
\[
 \frac{\epsilon^4}{2}\sum_{n=1}^N k_n^2 q_n^2
   +\frac{\epsilon^4}{8}\Big(\frac{2b}{\epsilon}\Big)^2
                            \sum_{n=0}^N p_n^2 .
\]
This controls the whole form, irrespective of mixed radial terms.

Squeeze and nondimensionalize every pair by $q_n=\sqrt{b\hbar}\,x_n$,
$p_n=\sqrt{\hbar/b}\,\kappa_n$, so $[x_n,\kappa_m]=i\delta_{nm}$. Put
$\lambda=b\hbar$, $\xi=(x_1,\ldots,x_N,\kappa_1,\ldots,\kappa_N)^T$,
$r_0=\kappa_0$. The actual partial quadratic is
\begin{align}
 \Xi_y(v)&=\lambda\chi_t(y)^2 X(v;\xi,r_0),\label{eq:X}\\
 X(v;\xi,r_0)&=\frac14\int_\epsilon^v s
             \big(l(s)^T\xi+h_0(s)r_0\big)^2 ds,\notag\\
 l&=(F_1',\ldots,F_N',H_1',\ldots,H_N')^T,\qquad
 h_0(s)=-f_0\epsilon/s^2 .\notag
\end{align}
The matrices of $X$ are independent of physical $\lambda$ and angular cutoff. The preceding flux computation implies
\begin{equation}
 X(1)\ge\frac{\epsilon^4}{2}\sum_{n=1}^N k_n^2 x_n^2
             +\frac{\epsilon^2}{2}\sum_{n=0}^N\kappa_n^2.
 \label{eq:lower}
\end{equation}
The coordinate $x_0$ drops out of the derivative in \eqref{eq:z}, but its conjugate momentum does not. On $(\xi,r_0)$ the full form is positive definite. Write
\[
 X(1)=\xi^TB\xi+2r_0h^T\xi+er_0^2,\quad
 v_0=B^{-1}h,\quad \zeta=e-h^TB^{-1}h>0 .
\]
A square completion must be a canonical change on \emph{all} pairs, not a conditional freezing of $r_0$. If $J$ denotes the standard symplectic matrix on the nonconstant pairs, the map
\begin{equation}
 \xi'=\xi+v_0r_0,\qquad r_0'=r_0,\qquad
 x_0'=x_0+v_0^TJ\xi
 \label{eq:shear}
\end{equation}
is symplectic: $\{\xi',x_0'\}=J(-Jv_0)-v_0=0$,
$\{\xi',\xi'^T\}=J$, $\{x_0',r_0'\}=1$, with the remaining cross brackets zero. It transforms $X(1)$ to $\xi'^TB\xi'+\zeta (r_0')^2$.

Apply Williamson's symplectic normal form \cite{Williamson} to the entire matrix $B>0$, giving coefficients $\nu_j>0$ on each paired coordinate, $j=1,\ldots,N$. This follows by orthogonal skew-block reduction of $B^{1/2}JB^{1/2}$ and congruence back to canonical variables. Put $\nu_{\max}=\max_j\nu_j$. Scale the remaining canonical pair as
$r_0'=\sqrt{\nu_{\max}/\zeta}\,P_0$, $x_0'=\sqrt{\zeta/\nu_{\max}}\,Q_0$.
In the resulting dimensionless frame $z=(Q_0,\ldots,Q_N,P_0,\ldots,P_N)$ the final form is exactly
\begin{equation}
 \Xi_y(1)=\lambda\chi_t(y)^2
          \left[\nu_{\max}P_0^2+
                 \sum_{j=1}^N\nu_j(Q_j^2+P_j^2)\right].
 \label{eq:normal}
\end{equation}
Every linear canonical change is implemented by a metaplectic unitary in this finite system, as in the standard Weyl calculus \cite{Folland}. All pairs remain quantum, including a normalizable vacuum of the transformed constant pair in the seed construction below.

For each cap, fix the physical radius $R$ so that
\begin{equation}
 \lambda\chi_*^2\nu_{\max}=\eta,\qquad
 R^2=\frac{8\pi G_N\hbar\,\chi_*^2\nu_{\max}}{\epsilon\eta}.
 \label{eq:tune}
\end{equation}
For each finite $N$ this is a genuine positive radius. The physical radius is fixed within each stipulated model. In particular $1/2<\eta<1$ is attainable, not an arbitrarily assumed oscillator coefficient. In the final frame let $B_y(v)$ denote the real matrix of $\Xi_y(v)$. Equations \eqref{eq:X} and \eqref{eq:normal} imply
\begin{equation}
 0\le B_y(v)\le B_y(1)\le\eta I .
 \label{eq:matrix}
\end{equation}
These are classical matrix inequalities preserved by the full linear congruence. They do \emph{not} imply exponential inequalities of noncommuting quantum operators. We will use this bound only through the spectral estimate in Section~\ref{sec:clock}.

\section{Joint covariant readout}\label{sec:joint}

Specify the multidimensional Weyl displacement $D(q,p)=\exp[i(p\cdot\widehat Q-q\cdot\widehat P)]$. The covariant phase-space family of interest (cf.~\cite{Werner,BLW}) is
\[
 M_\sigma(dz)=(2\pi)^{-m}D(z)\sigma D(z)^*\,dz ,
\]
where $\sigma$ is any positive trace-one density, with no Gaussian or moment assumption. After this readout the reported scalar is exactly the original $f(z)$ of \eqref{eq:f}. Normalization is genuine: for two square-integrable vectors the integral of the squared overlap $|\langle\psi,D(q,p)\phi\rangle|^2$ against $(2\pi)^{-m}dq\,dp$ equals $\|\psi\|^2\|\phi\|^2$, by Parseval in $p$ and integration in $q$ using the displacement action $e^{ip\cdot(x-q/2)}\phi(x-q)$. The spectral decomposition of $\sigma$ gives normalization by Tonelli. The induced effect $E_\sigma=\int f(z)M_\sigma(dz)$ then satisfies $0\le E_\sigma\le I$.

For the actual coherent input $|c\rangle=D(c)|0\rangle$, phases cancel in the POVM law, which is $(2\pi)^{-m}\langle c-z|\sigma|c-z\rangle dz$. The outcome is $c+U$ with probability
\[
 d\mu_\sigma(u)=(2\pi)^{-m}\langle-u|\sigma|-u\rangle\,du .
\]
This reflected Husimi law is independent of the input center. Its characteristic function is
\begin{equation}
 \Phi_\sigma(k)=e^{-|k|^2/4}\tr[\sigma e^{-ik\cdot\widehat z}].
 \label{eq:Husimi}
\end{equation}
One direct proof, avoiding any seed moment assumption, uses the position marginal. For a pure seed $\phi$, the coherent-state Gaussian wave function and Parseval in momentum give the unreflected marginal
\[
 \int(2\pi)^{-m}|\langle q,p|\phi\rangle|^2dp
   =\int \pi^{-m/2}e^{-|x-q|^2}|\phi(x)|^2dx.
\]
The same holds for a mixed seed by its positive spectral resolution. Its position characteristic is thus the seed position characteristic multiplied by $e^{-|k_Q|^2/4}$. A real orthogonal symplectic rotation (a passive unitary transformation of the oscillators) maps any direction $k$ to a pure position direction and preserves the vacuum and coherent family. This establishes the full characteristic formula; reflection supplies its minus sign. In particular a vacuum seed has covariance one per real readout coordinate, not $1/2$, because both the input and measurement contribute vacuum fluctuations.

\subsection{Exact arbitrary-seed minimax value}
The true scalar $f$ is even and $f(0)=1$. At the zero coherent center the genuine coherent resolution gives
\[
 F_\sigma(0)=\tr(\sigma K),\qquad
 K=\int f(z)|z\rangle\langle z|\frac{dz}{(2\pi)^m}.
\]
This is a bounded positive anti-Wick operator on the seed space, not the focusing Weyl operator. Its angular integral consists of tensor factors. For a paired coordinate, integration against $e^{-\gamma(q^2+p^2)}$, $\gamma=\eta_j w$, is diagonal in number: putting $\alpha_c=(q+ip)/\sqrt2$ and $t=|\alpha_c|^2$, the coherent expansion and phase integral give eigenvalues
\[
 \int_0^\infty e^{-(1+2\gamma)t}t^l\,dt/l!
 =(1+2\gamma)^{-l-1}.
\]
For the unpaired report $e^{-\eta w p_0^2}$, integration over $q_0$ gives the Gaussian momentum marginal of the coherent resolution (by Parseval), namely convolution in momentum by $\pi^{-1/2}\exp(-p^2)$. Hence its anti-Wick operator is multiplication by $(1+\eta w)^{-1/2}\exp[-\eta w P_0^2/(1+\eta w)]$. With $n_j$ the nonconstant oscillator number operator,
\begin{equation}
 K=\int A(w)e^{-d_w P_0^2}\otimes\prod_{j=1}^N r_j(w)^{n_j}\,d\varpi,\quad
 d_w=\frac{\eta w}{1+\eta w},\quad r_j(w)=(1+2\eta_jw)^{-1}.
 \label{eq:K}
\end{equation}
Positive Fubini justifies the angular integration even for general densities.

All factors have norm at most one, and the joint nonconstant vacuum together with normalized constant-momentum packets concentrating at $p=0$ approaches the factor maximum simultaneously at every angle. Thus $\|K\|=M_*$. For any normal density and $w>0$ the momentum multiplier is strictly smaller than one in expectation: its eigenvalue one would require support on the Lebesgue-null momentum point $p=0$. The plateau has positive measure, so $\tr(\sigma K)<M_*$. Consequently
\begin{equation}
 {\cal E}(\sigma)\ge 1-\tr(\sigma K)>1-M_* .
 \label{eq:strict}
\end{equation}
This lower argument requires neither Gaussianity nor moments of the seed.

For a sharp upper consider actual normalized pure product seeds $\psi_s\otimes\Omega$ with momentum wavefunction
\begin{equation}
 \psi_s(p)=(2\pi s)^{-1/4}e^{-p^2/(4s)},\quad s>0 .
 \label{eq:packet}
\end{equation}
Their $P_0$ and $Q_0$ variances are $s$ and $1/(4s)$, respectively. On the observed space (delete only $Q_0$), the readout noise characteristic from \eqref{eq:Husimi} is
\[
 \phi_s(k)=\exp[-(s+1/2)k_0^2/2-\tfrac12|k_{\rm pair}|^2]\in[0,1].
\]
The paired vacuum contributes variance one in each reported paired coordinate, including the coherent input spread. The true scalar on the observed coordinates is the Fourier transform of a positive probability measure $\mu_f$: each angle has Gaussian characteristic $\exp[-w(\eta p_0^2+\sum\eta_j(q_j^2+p_j^2))]$ in the argument coordinates, and the cap $w=0$ contributes the atom at zero. Thus $f-F_s$ is the Fourier transform of the positive measure $(1-\phi_s)\mu_f$; its absolute value is at most the mass, attained at zero. In particular
\begin{equation}
 {\cal E}(\psi_s\otimes\Omega)=1-F_s(0),\quad
 F_s(0)=\int \frac{\prod_j(1+2\eta_j w)^{-1}}
                    {\sqrt{1+(1+2s)\eta w}}\,d\varpi
 \longrightarrow M_* .
 \label{eq:sharp}
\end{equation}
The equality is an all-center uniform error, not merely a zero-center lower. Equations \eqref{eq:strict} and \eqref{eq:sharp} prove the first assertion. The infinite squeeze is only a sequence of ordinary normalizable seeds.

\section{The positive uncut clock}\label{sec:clock}

\begin{lemma}[Coherent vectors in positive exponential domains]\label{lem:exp}
Let $C$ be any real symmetric $2m$-dimensional matrix with
$0\le C\le\eta I$, $0<\eta<1$. Use dimensionless canonical commutators $[Q_j,P_k]=i\delta_{jk}$ and the positive self-adjoint quadratic
$H_C=\Op(z^TCz)$. For every standard multimode coherent vector $|c\rangle$ of real phase-space center $c$,
\begin{equation}
 \|e^{H_C/2}|c\rangle\|^2
 \le (1-\eta)^{-m}
        \exp\!\left(\frac{\eta|c|^2}{1-\eta}\right).
 \label{eq:lemma}
\end{equation}
This is the actual positive spectral form, also when $C$ is singular.
\end{lemma}

\begin{proof}
First let $C>0$ and write $S^TCS=\diag(\nu_1,\ldots,\nu_m,\nu_1,\ldots,\nu_m)$ in a Williamson frame. The Weyl symbol of the bounded heat operator $e^{-sH_C}$, for $s\ge0$, is
\begin{align}
 A(s)e^{-z^TT(s)z},\quad
 A(s)&=\prod_i\sech(s\nu_i),\notag\\
 T(s)&=S^{-T}\diag(\tanh(s\nu_i),\tanh(s\nu_i))S^{-1}.
 \label{eq:heat}
\end{align}
Here and below paired diagonal entries are in canonical block order. Indeed, in one pair the scalar quadratic heat symbol for $\nu(Q^2+P^2)$ has prefactor $\sech(s\nu)$ and exponent $-\tanh(s\nu)(Q^2+P^2)$, by the Mehler kernel. It also follows by solving the quadratic Weyl heat equation with initial symbol 1: for ansatz $A e^{-\beta(Q^2+P^2)}$ the coefficients satisfy $\beta'=\nu(1-\beta^2)$ and $A'/A=-\nu\beta$. The product heat kernel and metaplectic covariance give \eqref{eq:heat}.

In the original coordinates the standard coherent Wigner density is precisely $\pi^{-m}e^{-|z-c|^2}$. Gaussian integration, for $s\ge0$, yields the actual heat expectation
\begin{equation}
 L_c(s)= A(s)\det(I+T(s))^{-1/2}
           \exp[-c^TT(s)(I+T(s))^{-1}c].
 \label{eq:Laplace}
\end{equation}
There is no covariance assumption about the coherent state expressed in the Williamson coordinates.

For real $s\in(-1/\eta,0]$ one has $0\le -T(s)\le |s|C\le |s|\eta I$, by the scalar inequality $\tanh(|s|\nu_i)\le |s|\nu_i$ followed by congruence. Thus all real denominators of \eqref{eq:Laplace} remain nonzero there and the positive square-root branch is real analytic throughout $(-1/\eta,\infty)$, with a local holomorphic continuation near each point of this real interval. We must still justify that evaluating this formula at negative $s$ gives a finite \emph{spectral} exponential expectation.

Let $\mu_c$ be the positive spectral probability measure of $H_C$ in $|c\rangle$. At $s>0$, the $j$th derivative of the heat expectation is $(-1)^j\int E^j e^{-sE}\,d\mu_c(E)$. Monotone convergence as $s\downarrow0$, with analyticity of \eqref{eq:Laplace}, gives the finite moments $\int E^j\,d\mu_c(E)=(-1)^j L_c^{(j)}(0)$ for every $j$. The Taylor series near zero and monotone summation of the positive exponential series now give $\int e^{rE}d\mu_c(E)=L_c(-r)$ for small $r>0$.

For clarity, let $r_*=\sup\{r\ge0:\int e^{rE}d\mu_c<\infty\}$. It is positive. On $0<r<r_*$ the moment generating function is analytic locally by domination by a larger finite exponential, and agrees with $L_c(-r)$ on the common real interval by analytic uniqueness. If $r_*<1/\eta$, monotone limits of its derivatives as $r\uparrow r_*$ would yield every finite tilted moment $\int E^j e^{r_*E}d\mu_c$ equal to the corresponding derivatives of the real-analytic expression at $r_*$. This expression has a Taylor expansion of positive radius there. Summing its positive monomial moments under the tilted measure by monotone convergence therefore gives $\int e^{(r_*+h)E}d\mu_c<\infty$ for small $h>0$, a contradiction. Hence $r_*\ge1/\eta$, and evaluation at $r=1$ is justified. This argument requires only real-axis analytic continuation and positivity, not a claimed complex disk free of all possible denominator zeros.

At $s=-1$, put $U=-T(-1)$. The form is $0\le U\le C\le\eta I$ and $A(-1)\le1$. Consequently
\[
 \int e^E\,d\mu_c
 =A(-1)\det(I-U)^{-1/2}\exp[c^TU(I-U)^{-1}c]
 \le (1-\eta)^{-m}e^{\eta|c|^2/(1-\eta)} .
\]
The determinant bound uses $2m$ real coordinates. The last exponent uses scalar calculus of $U$ itself. At no step have we exponentiated an operator comparison of unrelated quadratics.

For $C\ge0$ possibly singular, take $C_h=C+hI$ with $h>0$ and $\eta+h<1$. On the finite Hermite span every real symmetric quadratic changes total excitation by at most two and has norm at most $K(M+2)$ on levels at most $M$, by the usual creation and annihilation formulas. Iteration bounds the norm of its $j$th power there by $K^j\prod_{i=0}^{j-1}(M+2i+2)$ times the original norm. Each finite Hermite vector is thus analytic for the symmetric quadratic, and Nelson's analytic vector theorem \cite{Nelson} gives essential self-adjointness on this common span. Since $C$ factors as a sum of real linear squares, its closure is nonnegative. This holds also for $C_h$.

On the common core $H_{C_h}f=H_C f+hH_I f\to H_C f$. The resolvent identity on the dense range of $(H_C+i)$ applied to core vectors, with the resolvents uniformly bounded by one, gives strong resolvent convergence. Bounded continuous spectral tests in a fixed vector consequently converge. Apply this to $\min(e^E,A)$ on $E\ge0$, first let $h\downarrow0$ in the bound just proved with $\eta+h$, and then $A\uparrow\infty$ by monotone convergence. This proves \eqref{eq:lemma} for the actual singular quadratic, without a fictitious invertible symplectic squeeze in a degenerate direction.
\end{proof}

This estimate is uniform in all orientations and ranks of the partial matrices, even if they fail to commute. In particular it covers the cyclic coordinate of the final form, the zero angular cap, and the initial radial cut.

\subsection{Application to the actual clock}

In the scalar polarization, \cite[Eq.~(4.18)]{Chandra} is the integral of squares of the Hermitian linear derivative of the profile. A real linear square equals its Weyl quadratic exactly. Thus the actual partial focusing operator is $H_{B_y(v)}$ in the notation of Lemma~\ref{lem:exp}, not the Weyl exponential of its classical quadratic. At fixed round density the ordering of the source's positive clock \cite[Eqs.~(5.4)--(5.5)]{Chandra} reduces to the quadratic form
\begin{equation}
 {\mathfrak C}[\psi]=\frac{R}{4\pi}\int_{S^2}\epsilon_0(y)
                  \int_\epsilon^1\|e^{H_{B_y(v)}/2}\psi\|^2\,dv .
 \label{eq:clock}
\end{equation}
This uses the full sphere and the uncut positive spectral exponential. The matrix dependence is measurable by the same common-core strong-resolvent argument as in the lemma. By \eqref{eq:matrix} and \eqref{eq:lemma},
\begin{equation}
 {\mathfrak C}[|c\rangle]\le
 R(1-\epsilon)(1-\eta)^{-(N+1)}
          \exp\!\left(\frac{\eta|c|^2}{1-\eta}\right).
 \label{eq:clockbound}
\end{equation}
The estimate includes every angle and every partial cut, including singular matrices. The finite coherent span is dense (orthogonality to the coherent family makes every coefficient of the entire Bargmann series vanish). It lies in the form domain by the integrated graph norm. The positive form is closed as the increasing limit of bounded forms with the spectral focusing exponential cut at a finite maximum. Explicitly a Cauchy sequence in the limiting form norm plus Hilbert norm converges in each bounded cutoff form norm, and taking a supremum preserves the uniform Cauchy bound. Monotone convergence gives \eqref{eq:clock}. Therefore it defines a densely defined positive self-adjoint operator $\widehat{\mathfrak C}$ by the closed form representation theorem. No density result for the unprojected full nonlinear gravitational clock is inferred.

\section{Critical seed mean-clock budget}
The decisive structural fact is stronger than $Q_0$ being absent at the final cut: it is absent from \emph{every} partial focusing matrix. Indeed the initial constant coordinate contributes a constant profile in \eqref{eq:z}, and the inverse of shear \eqref{eq:shear} expresses the original nonconstant pairs and constant momentum in terms of the transformed nonconstant pairs and momentum alone. The final scaling preserves this. Thus, in zero-pair momentum representation, $H_{B_y(v)}$ is the direct integral of nonnegative affine-quadratic closures $H_{y,v}(p)$ on the other pairs. Each is a sum of squares of affine Hermitian linear forms. For $p$ in compact sets its coefficients vary continuously, and the finite-Hermite analytic-vector argument in Lemma~\ref{lem:exp} applies to the affine quadratics as well. The measurable direct integral agrees on the full finite Hermite core with the original full quadratic (its momentum wavefunctions are Gaussian times polynomials), hence equals its unique closure. This proves the fibre description without assuming any clock commutation with nonconstant numbers.

In particular $H_{y,v}(0)$ has PSD nonconstant matrix bounded by $\eta I$. The spectral lemma gives
\[
 R(1-\epsilon)\le B_*\le R(1-\epsilon)(1-\eta)^{-N}.
\]
The trace of the positive clock in a density is defined as an extended expectation of its closed form, equivalently by positive spectral truncations or spectral decomposition of the density.

\subsection{Sufficiency of larger budgets}
The seed \eqref{eq:packet} tensor $\Omega$ is obtained from the full vacuum by a metaplectic dilation of pair zero, under which $P_0$ is pulled back to $\sqrt{2s}P_0$ and $Q_0$ to $Q_0/\sqrt{2s}$. Since the partial matrices annihilate the $Q_0$ direction, their effective transformed matrices are congruences by a contraction for $0<s\le1/2$, hence PSD with norm at most $\eta$. They converge as $s\downarrow0$ to the actual $p=0$ fibre matrix acting trivially on pair zero. The common finite Hermite core and resolvent argument of Lemma~\ref{lem:exp} give strong resolvent convergence of these pulled-back operators $H_s$ for every cut and angle.

Choose $t>1$ with $t\eta<1$. By the same spectral lemma in the full vacuum $\Omega_{\rm full}$,
\[
 \langle\Omega_{\rm full},e^{tH_s}\Omega_{\rm full}\rangle
 \le(1-t\eta)^{-m}.
\]
Thus exp$(H_s)$ contributions from spectral values $E>K_0$ are at most $e^{-(t-1)K_0}(1-t\eta)^{-m}$. Bounded continuous spectral tests converge; these uniform exponential tails pass convergence to the uncut exponentials. Angular and radial integration are dominated by the same bound. Therefore the actual seed means satisfy
\begin{equation}
 b_s={\mathfrak C}[\psi_s\otimes\Omega]\longrightarrow B_*.
 \label{eq:meanconv}
\end{equation}
For every fixed $B>B_*$ the sharp sequence is eventually feasible, proving equality above threshold. No operator exponential order comparison has been used.

\subsection{Necessity of the threshold}
Let $\sigma_l$ be any sequence with $\mathcal E(\sigma_l)\to1-M_*$. By \eqref{eq:strict}, $M_*-\tr(\sigma_lK)\to0$. If $a_{\rm pl}=\varpi\{w=1\}>0$, positivity of the integrands of $M_*I-K$ gives the actual deficit inequality
\[
 M_*I-K\ge a_{\rm pl}A(1)
   [I-e^{-d_1P_0^2}\otimes\prod_j r_j(1)^{n_j}].
\]
The commuting factors \emph{within this bounded operator} give two lower bounds for its bracket: $(1-\max_j r_j(1))(I-V)$ for $V=I_0\otimes|\Omega\rangle\langle\Omega|$, and $1-e^{-d_1P_0^2}$. Therefore $\tr(\sigma_l V)\to1$ and the $P_0$ marginal mass outside $[-u,u]$ tends to zero for every $u>0$. This is concentration in probability, not a claim of bounded moments. For large $l$ the normalized compression $\bar\sigma_l=V\sigma_lV/\tr(\sigma_l V)$ differs from $\sigma_l$ in trace norm by a quantity tending to zero: by purification, its half trace distance is bounded by $\sqrt{1-\tr(\sigma_l V)}$. It is a constant-pair density tensored with the nonconstant vacuum, with momentum law $\mu_l\Rightarrow\delta_0$. We do not compare the unbounded clock under this compression.

Instead define the genuinely bounded operator
\[
 C_T= R\int d\varpi(y)\int_\epsilon^1 \min(e^{H_{y,v}},T)\,dv,
 \qquad T\ge1,
\]
where $H_{y,v}=H_{B_y(v)}$ before fibre decomposition. Its norm is at most $R(1-\epsilon)T$, and $C_T$ increases in forms to the clock. In the vacuum-compressed space it is multiplication by
\[
 b_T(p)= R\int d\varpi(y)\int_\epsilon^1
       \langle\Omega,\min(e^{H_{y,v}(p)},T)\Omega\rangle\,dv.
\]
This is bounded continuous in $p$: convergence on the common Hermite core gives fibre strong resolvent continuity, bounded continuous spectral tests converge, and bounded convergence passes through the angular and cut integrals. Consequently
\[
 \tr(\sigma_l C_T)=\tr(\bar\sigma_l C_T)+o(1)
                  =\int b_T(p)d\mu_l(p)+o(1)\ \longrightarrow b_T(0).
\]
Since $C_T$ is below the clock as a form, monotone convergence in the fibre and integrals yields
\begin{equation}
 \liminf_l\tr(\sigma_l\widehat{\mathfrak C})\ge
 \sup_T b_T(0)=B_*.
 \label{eq:lsc}
\end{equation}
The proof never assumes that the clock commutes with $V$ or with the paired number operators. If a nonempty fixed budget $B<B_*$ had infimum $1-M_*$, a feasible near-optimal sequence would contradict \eqref{eq:lsc}. This establishes strict excess, without claiming its magnitude or feasibility for all budgets.

At equality, suppose $\sigma_-$ has mean $b_-<B_*$. When $b_s>B_*$ mix the sharp sequence with $\sigma_-$ at weight
\[
 \theta_s=\frac{b_s-B_*}{b_s-b_-},
\]
and take weight zero otherwise. The mean is now at most $B_*$ and $\theta_s\to0$ by \eqref{eq:meanconv}. Since the report and target are in $[0,1]$ and means are affine in the seed, the resulting error is at most $\mathcal E(\psi_s\otimes\Omega)+\theta_s$. Hence the infimum at $B_*$ equals $1-M_*$. If no strictly lower-mean density exists, the feasible class at equality depends on the clock spectral minimum and its possible eigenspace; the fibre limit by itself does not settle this. We next establish the strict-lower-mean condition on an actual thin-cut subfamily.

\section{Critical equality for the genuine two-pair thin cut}
Take $N=1$, $d=1-\epsilon>0$, $k=\pi/d$, $t=(v-\epsilon)/d$, with a fixed angular section and $\eta\in(1/2,1)$. Equations \eqref{eq:z} give
\[
 F=-\frac{2}{\sqrt d\,v}(\epsilon\cos^2\theta+k^{-1}\sin\theta\cos\theta),
 \quad H=\frac{2}{\sqrt d\,kv}\sin\theta\cos\theta,\quad\theta=\pi t .
\]
Direct differentiation yields
\begin{align*}
 F'&=\frac{2}{\sqrt d}\left[
 \frac{\epsilon k\sin 2\theta-\cos 2\theta}{v}
 +\frac{\epsilon\cos^2\theta+k^{-1}\sin\theta\cos\theta}{v^2}\right],\\
 H'&=\frac{2}{\sqrt d}\left[\frac{\cos2\theta}{v}
                        -\frac{\sin\theta\cos\theta}{kv^2}\right].
\end{align*}
Hence uniformly for $0\le t\le1$ as $d\downarrow0$,
\[
 F'=2\pi d^{-3/2}(\sin2\pi t+O(d)),\qquad
 H'=2d^{-1/2}(\cos2\pi t+O(d)).
\]
These are absolute uniform error bounds inside the brackets, valid also at zeros. Write $u(t)=(\sin2\pi t,\cos2\pi t)^T$; balance the nonconstant pair with determinant-one canonical matrix $D_d=\diag(\sqrt{d/\pi},\sqrt{\pi/d})$. At $p=0$ the earlier full shear is identity on the nonconstant coordinates. The balanced partial Gram block, including the actual weight $v/4$, is
\[
 A_d(t)=\tfrac14\int_\epsilon^{\epsilon+dt}
     v D_d^T(F',H')^T(F',H')D_d\,dv
      =\frac{\pi}{d}\left[\int_0^t u(s)u(s)^Tds+O(d)\right].
\]
In particular $A_d(1)=(\pi/(2d))(I+O(d))$. Put $\nu_d=\sqrt{\det A_d(1)}$, $T_d=\nu_d^{1/2}A_d(1)^{-1/2}$ so $T_d$ is symplectic in this pair, $T_d=I+O(d)$ and $T_d^T A_d(1)T_d=\nu_d I$. This realizes the exact end Williamson frame in the nonconstant pair; the constant-pair Schur rescaling is unchanged. Tune the physical radius as in \eqref{eq:tune} with $\nu_{\max}=\nu_d$ for each $d$, and freeze it thereafter. The actual fibre matrix is then
\begin{equation}
 C_d(y,t)=\frac{\eta w(y)}{\nu_d}T_d^T A_d(t)T_d
 \ \longrightarrow\
 C_\infty(y,t)=2\eta w(y)\int_0^t u(s)u(s)^Tds .
 \label{eq:thin}
\end{equation}
Convergence is uniform on all angles and cuts; both finite and limiting matrices are PSD $\le\eta I$. Crucially
\[
 (C_\infty)_{12}=\frac{\eta w(y)}{4\pi}(1-\cos4\pi t)
\]
is nonnegative everywhere and strictly positive on a set of positive angular-time measure.

For one pair let $\nu=\sqrt{\det C}$, $U=(\tanh\nu/\nu)C$ with the continuous convention at $\nu=0$. The metaplectic squeeze with $S_a=\exp(a J_+)$, $J_+=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$, pulls the coordinate vector back by $S_a$ and transforms the vacuum to $\Omega_a$. For $\eta e^{2|a|}<1$ the genuine spectral Gaussian formula of Lemma~\ref{lem:exp}, applied to $S_a^T C S_a$, gives
\begin{equation}
 G(C,a)=\langle\Omega_a,e^{H_C}\Omega_a\rangle
   =\frac{\sech\nu}{\sqrt{\det(I-S_a^T U S_a)}} .
 \label{eq:G}
\end{equation}
For singular $C$ the formula follows by positive definite approximants, common-core strong resolvent and the uniform higher exponential moment using $t_h>1$ such that $t_h\eta e^{2|a|}<1$, as in the preceding convergence argument. Since $\det S_a=1$, the denominator determinant is $1-\tr(S_a^TUS_a)+\det U$. Differentiation at $a=0$ thus gives
\[
 \partial_a G(C,0)=2\sech\nu\,U_{12}\det(I-U)^{-3/2}.
\]
All expressions are continuous, with the determinant uniformly away from zero for small $|a|$. With $I_d(a)=\int d\varpi\int_0^1 G(C_d(y,t),a)\,dt$, \eqref{eq:thin} proves $I_d'(0)\to I_\infty'(0)>0$, strictly by the positive plateau and the displayed cross entry. A small negative $a$ therefore strictly decreases the integrated fibre mean for every sufficiently thin fixed $d$. Multiplying by $R(d)d>0$ preserves the inequality
\[
 R(d)d I_d(a)<R(d)d I_d(0)=B_*.
\]
The analysis uses neither an exponential of the integrated quadratic nor the sign of partial cross entries at an arbitrary cut thickness.

Finally take the actual normalized full seed $\psi_s\otimes\Omega_a$ with $\psi_s$ from \eqref{eq:packet}, $s>0$. Its constant momentum variance is finite and nonzero, and its conjugate variance is finite for each such $s$. Pulling back all full partial matrices by the two metaplectic transformations leaves their norm bounded by $\eta e^{2|a|}<1$: as before $Q_0$ is absent, the effective momentum scaling is a contraction, and the other pair scales with norm $e^{|a|}$. The matrices tend to the squeezed $p=0$ block, with the Hamiltonian acting trivially on the constant pair. The same common-core convergence and uniform higher exponential moment establish
\[
 {\mathfrak C}[\psi_s\otimes\Omega_a]\longrightarrow R(d)d I_d(a)<B_*.
\]
Thus some finite $s>0$ supplies a normal density $\sigma_-$ with strictly smaller mean clock. The mixture construction proves the critical equality in Theorem~\ref{thm:main} for this genuine subfamily. This does not assert a fixed-radius thin-cut limit, or critical equality for arbitrary thickness or dimension.

\section{Scope}
The obstruction and sharp limiting risk concern exactly the prescribed joint reporting contract with the bare center target. Changing the scalar postprocessing or the target is a distinct problem. The mean-clock budget condition is a stipulated resource on the seed rather than a universal gravitational or device law; the unconstrained case permits increasing constant-position variance. The significant difference from an ordinary oscillator energy constraint is that the constant coordinate is absent from every actual partial focusing quadratic. The true positive uncut clock remains finite on nominal coherent inputs by \eqref{eq:clockbound}; compressing such inputs to a spectral projection of the clock would change the covariance contract and is not used in the all-center theorem. The positive risk and its nonattainment do not require a negative Weyl focusing operator. All conclusions remain within the finite restricted polarized chart.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research, proof checking and manuscript preparation.

\end{document}